\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The saturation function of every forbidden sequence is bounded or linear}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Sat}{\operatorname{Sat}}
\newcommand{\Ex}{\operatorname{Ex}}
\newcommand{\file}[1]{\texttt{#1}}

\title[Sequence saturation is bounded or linear]{The saturation function of every forbidden sequence is bounded or linear}
\author{Dylan Ireland}
\date{December 2026}
\subjclass[2020]{05D99, 68R15, 05A05}
\keywords{sequence saturation, generalized Davenport-Schinzel sequence, saturation function, formation width}

\begin{document}

\begin{abstract}
Let $u$ be a sequence with $r$ different letters. The saturation function $\mathrm{Sat}(n,u)$ is the least length of a
sequence over $n$ letters in which any $r$ consecutive letters are different, which has no subsequence isomorphic to
$u$, and which loses one of these two properties whenever a letter is inserted. Anand, Geneson, Kaustav and Tsai proved
that $\mathrm{Sat}(n,u)$ is bounded or at least $n$ for all $n$, and conjectured that it is always $O(1)$ or
$\Theta(n)$. The missing bound $\mathrm{Sat}(n,u)=O(n)$, which Kanungo stated as a conjecture of its own, was known for
sequences with two letters and for some other families. We prove it for every $u$, with an explicit constant. We start
from increasing and decreasing lists of almost all letters, as many of them as are possible without a copy of $u$. An
argument of Klazar, based on the theorem of Erd\H{o}s and Szekeres, shows that every sequence without $u$ that arises
from this start by insertions has linear length.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Saturated sequences}

Two sequences are \emph{isomorphic} if a one-to-one renaming of the letters turns one into the other. A sequence $s$
\emph{contains} $u$ if some subsequence of $s$, not necessarily of consecutive letters, is isomorphic to $u$. Such a
subsequence is a \emph{copy} of $u$. If there is none, then $s$ \emph{avoids} $u$. A sequence is \emph{$r$-sparse} if
equal letters in it are at distance at least $r$, so that any $r$ consecutive letters are different.

Throughout, $u$ is a sequence of length $m\ge1$ with exactly $r$ different letters. An $r$-sparse sequence $s$ over the
alphabet $[n]=\{1,2,\dots,n\}$ that avoids $u$ is \emph{$u$-saturated} if every insertion of a letter of $[n]$ into $s$, at
any place and also at the two ends, gives a sequence that is not $r$-sparse or contains $u$. Not every letter of $[n]$ has
to occur in $s$. Let $\Sat(n,u)$ be the least length of a $u$-saturated sequence over $[n]$, and $\Ex(n,u)$ the greatest
length of an $r$-sparse sequence over $[n]$ that avoids $u$. A longest such sequence is saturated, so
$\Sat(n,u)\le\Ex(n,u)$.

The function $\Ex$ belongs to the theory of generalized Davenport-Schinzel sequences \cite{KlazarSurvey}. It often grows
faster than linearly, for example for $u=ababa$. The function $\Sat$ was introduced by Anand, Geneson, Kaustav and Tsai
\cite{AGKT}, who write $\mathrm{Sat}(u,n)$ and call the following perhaps the biggest remaining open problem about it.

\begin{conjecture}[Anand, Geneson, Kaustav and Tsai {\cite[Conjecture 5.1]{AGKT}}]\label{conj:main}
For every sequence $u$, either $\Sat(n,u)=\Theta(n)$ or $\Sat(n,u)=O(1)$.
\end{conjecture}

One half is known: either $\Sat(n,u)\ge n$ for all $n$, or $\Sat(n,u)=O(1)$ \cite[Lemma 3.9]{AGKT}. So the conjecture is
equivalent to $\Sat(n,u)=O(n)$ for every $u$, and this is Conjecture 1 of Kanungo \cite{Kanungo}.

\subsection{What was known}

Since $\Sat(n,u)\le\Ex(n,u)$, the linear bound holds if $\Ex(n,u)=O(n)$. With a theorem of Klazar and Valtr \cite{KV}
this gives the case $u=a_1a_2\cdots a_k\cdots a_2a_1$ \cite[Corollary 3.6]{AGKT}. The same paper has the bound
$\Sat(n,u)\le2mn$ for $r=2$ (Corollary 3.13), a linear bound for the powers $(a_1a_2\cdots a_k)^l$ (Lemma 3.4), and
$\Sat(n,u')<\Sat(n,u)+rn$ if $u'$ is $u$ followed by one more copy of its last letter (Theorem 3.12). Kanungo
\cite[Theorem 1]{Kanungo} added the sequences $abcabc\cdots$, the sequences $aa\cdots bb$ that are not a concatenation of two
sequences without a common letter, and a class of further sequences with three letters.

For graphs the linear bound is a theorem of K\'aszonyi and Tuza \cite{KT}, and for $0$-$1$ matrices Fulek and Keszegh
proved the dichotomy \cite[Theorem 1.3]{FK}. For oriented graphs both are false \cite[Theorem 1.10]{BK}.

\subsection{The result}

\begin{theorem}\label{thm:main}
Let $u$ be a sequence of length $m$ with exactly $r$ different letters. Then
\[
  \Sat(n,u)\le C\,n\quad\text{for all }n\ge1,\qquad\text{where }C=(2rm+r^4)^{r+2}.
\]
\end{theorem}

\begin{corollary}\label{cor:main}
Conjecture~\ref{conj:main} is true. For every $u$, either $\Sat(n,u)$ is bounded, or $n\le\Sat(n,u)\le Cn$ for all
$n\ge1$.
\end{corollary}

\begin{proof}
The lower bound is \cite[Lemma 3.9]{AGKT}: if $\Sat(n_0,u)<n_0$ for some $n_0$, then a shortest $u$-saturated sequence
over $[n_0]$ misses some $y\in[n_0]$. For $n>n_0$ it is also $u$-saturated over $[n]$, because inserting a letter
$x\notin[n_0]$ has, up to renaming, the same effect as inserting $y$ at the same place. So $\Sat(n,u)<n_0$ for all $n\ge n_0$.
\end{proof}

For example, $\Sat(n,u)=\Theta(n)$ if $u$ has length at least $3$ and fewer than three letters that occur only once, by
\cite[Corollary 3.16]{AGKT}. We have not tried to make $C$ small. For $r=2$ the bound $2mn$ is much better.

\subsection{The idea}

We start from an object that avoids the forbidden one and is so rich that not much can be added to it. This idea is known
from other saturation problems. K\'aszonyi and Tuza \cite{KT} use a graph in which a fixed number of vertices is joined to
all others, see \cite[Section 1]{CFFS}, and Fulek and Keszegh \cite{FK} use a matrix in which a fixed number of rows and
columns is filled with ones. Our start consists of increasing and decreasing lists of almost all letters, as many of them
as are possible without a copy of $u$. Their number is one less than the formation width of $u$, which Geneson, Prasad
and Tidor \cite{Formations} introduced to bound $\Ex(n,u)$. That not much can be added follows from an argument with
which Klazar proved $\Ex(n,u)=O(n)$ for $u=a_1\cdots a_ra_1\cdots a_r$ \cite[Example 5]{KlazarSurvey}: cut the sequence
into pieces and apply the theorem of Erd\H{o}s and Szekeres \cite{ES} twice. What is new is the choice of the start.

\section{Proof of the theorem}

The following rough bound is due to Klazar \cite[Lemma 1.1]{Klazar}.

\begin{lemma}\label{lem:finite}
We have $\Ex(k,u)\le rmk^r$ for all $k\ge1$.
\end{lemma}

\begin{proof}
Cut an $r$-sparse sequence over $[k]$ that avoids $u$ into pieces of $r$ consecutive letters and a rest of length at most
$r-1$. Every piece has $r$ different letters. If $m$ pieces had the same set of letters, the sequence would contain $u$:
write $u$ with these letters and take its $i$th letter from the $i$th of these pieces. So there are at most $(m-1)k^r$
pieces, and the length is at most $r(m-1)k^r+r-1\le rmk^r$.
\end{proof}

\subsection{Good words}

For a finite set $X$ of integers let $I(X)$ be the list of its elements in increasing order, and $D(X)$ the list in
decreasing order. For a word $T=T_1T_2\cdots T_l$ with letters $I$ and $D$ let $T(X)=T_1(X)\,T_2(X)\cdots T_l(X)$. For
example, $T=ID$ and $X=\{1,2,3\}$ give $1\,2\,3\,3\,2\,1$. If $Y\subseteq X$, then the elements of $Y$ form the subsequence
$T(Y)$ of $T(X)$. If $|X|=|Y|$, then $T(X)$ and $T(Y)$ are isomorphic. Since a copy of $u$ has exactly $r$ different
letters, $T(X)$ contains $u$ either for all finite sets $X$ with at least $r$ elements or for no finite set $X$. We call
$T$ \emph{bad} in the first case and \emph{good} in the second.

Every word of length at least $m$ is bad, because we can take the $i$th letter of $u$ from the $i$th list. The empty
word is good. Let $t$ be the greatest length of a good word. Then $0\le t\le m-1$, and all words of length $t+1$ are bad.
In other words, $t+1$ is the formation width of $u$ \cite[Corollary 12]{Formations}. We fix a good word
$T=T_1T_2\cdots T_t$ of length $t$.

\subsection{The start and its completion}

If $t=0$, then the word $I$ is bad, so the list $1\,2\cdots r$ contains $u$, and all letters of $u$ are different. Then
every $r$-sparse sequence of length at least $r$ contains $u$, and $\Sat(n,u)\le r-1\le Cn$. From now on let $t\ge1$. We put
$R=2(t-1)r+(r-1)^4+1$ and $N=2rm+r^4$, so that $C=N^{r+2}$. Since $r\le(r-1)^4+1\le r^4$, we have $(2t-1)r\le R\le N$. If
$n<(2t-1)r$, then $\Sat(n,u)\le\Ex(n,u)\le\Ex(R,u)\le rmN^r\le Cn$ by Lemma~\ref{lem:finite}. So let $n\ge(2t-1)r$. For
$1\le i\le t$ let
\[
  X_i=\{(i-1)r+1,\,\dots,\,n-(i-1)r\},\qquad\text{and let}\qquad s_0=T_1(X_1)\,T_2(X_2)\cdots T_t(X_t).
\]
Thus $X_1=[n]$, we get $X_{i+1}$ from $X_i$ by removing the $r$ smallest and the $r$ greatest elements, and $X_t$ has
$n-2(t-1)r\ge r$ elements. For example, if $u=abcacbc$, then $t=3$, the word $IDI$ is good, and $s_0$ consists of
the lists $1,2,\dots,n$ and $n-3,n-4,\dots,4$ and $7,8,\dots,n-6$.

The sequence $s_0$ avoids $u$, because it is a subsequence of $T([n])$. It is also $r$-sparse: let $x$ occur in
$T_i(X_i)$ and in $T_j(X_j)$, where $i<j$. The last $r$ letters of $T_i(X_i)$ are the $r$ greatest or the $r$ smallest
elements of $X_i$. They are not in $X_{i+1}$, which contains $X_j$. So $x$ is not one of them, and they stand between the
two occurrences of $x$.

Now insert letters of $[n]$ into $s_0$, one after the other and at any places, so that the sequence stays $r$-sparse and
avoids $u$, until no such insertion is possible. This comes to an end, because the length never exceeds $\Ex(n,u)$. The
last sequence $s$ is $u$-saturated, and $s_0$ is a subsequence of $s$. It remains to show that $s$ is short.

\begin{proposition}\label{prop:length}
Let $t\ge1$ and $n\ge(2t-1)r$. If an $r$-sparse sequence $s$ over $[n]$ avoids $u$ and has $s_0$ as a subsequence, then its
length is at most $t(n+1)\Ex(R,u)$.
\end{proposition}

\begin{proof}
Cut $s$ into $t$ consecutive parts $J_1,J_2,\dots,J_t$ so that $T_i(X_i)$ is a subsequence of $J_i$ for every $i$. We fix
$i$ and show that $J_i$ has length at most $(n+1)\Ex(R,u)$. Cut $J_i$ from left to right into blocks $B_1,B_2,\dots,B_q$,
each as short as possible with exactly $R$ different letters, and a rest with fewer than $R$ different letters. We claim
that every block $B_k$ contains a letter that does not occur in $J_i$ after $B_k$.

Suppose that this is false for $B_k$. Let $P$ be the list of the $R$ letters of $B_k$ in the order of their first
occurrences in $B_k$, and let $Q$ be the list of the same letters in the order of their first occurrences in $J_i$ after
$B_k$. Then $PQ$ is a subsequence of $J_i$. At most $2(t-1)r$ of these letters are not in $X_t$, so at least $(r-1)^4+1$ are
in $X_t$. By the theorem of Erd\H{o}s and Szekeres \cite{ES}, every list of $(a-1)^2+1$ different numbers has a monotone
subsequence with $a$ numbers. We apply it with $a=(r-1)^2+1$ to those letters of $P$ that are in $X_t$, and then with $a=r$
to the letters that we have found, in the order of $Q$. This gives a set $Z\subseteq X_t$ of $r$ letters that stand in
monotone order in $P$ and also in $Q$. So there are $V,W\in\{I,D\}$ such that $V(Z)\,W(Z)$ is a subsequence of $PQ$. Since
$Z\subseteq X_j$ for all $j$, the sequence
\[
  T_1(Z)\cdots T_{i-1}(Z)\;V(Z)\,W(Z)\;T_{i+1}(Z)\cdots T_t(Z)
\]
is a subsequence of $s$. It belongs to a word of length $t+1$, and this word is bad. So $s$ contains $u$, a contradiction.
This proves the claim.

Choose a letter as in the claim for every block. The letter of a later block occurs after $B_k$, the letter of $B_k$ does
not. So these $q$ letters are different, and $q\le n$. Hence $J_i$ consists of at most $n+1$ pieces, the blocks and the
rest. Every piece consists of consecutive letters of $s$, at most $R$ of them different. So it is $r$-sparse and avoids
$u$, and its length is at most $\Ex(R,u)$.
\end{proof}

Proposition~\ref{prop:length} and Lemma~\ref{lem:finite} complete the proof of Theorem~\ref{thm:main}: since $t\le m$ and
$2rm^2\le N^2$,
\[
  \Sat(n,u)\le t(n+1)\Ex(R,u)\le m\cdot2n\cdot rmN^r\le N^{r+2}\,n=Cn .
\]

\section{Remarks}

\begin{remark}\label{rem:order}
The order of the insertions does not matter. Algorithm 1 of \cite{Kanungo} always inserts the smallest possible letter at
the leftmost possible place. If it starts from $s_0$, it ends with a sequence of linear length. Conjecture 2 of
\cite{Kanungo} says that this is also true for its original start $1\,2\cdots(r-1)$. We do not prove that.
\end{remark}

\begin{remark}\label{rem:versions}
In Section 2 of \cite{Kanungo} letters are inserted only between two consecutive letters of $s$. Taken literally, this
asks for less, so the least length can only become smaller, and Theorem~\ref{thm:main} holds for this version too.
\end{remark}

\begin{remark}\label{rem:families}
The dichotomy also holds for families. Here the $r$-sparse sequences have to avoid all members of a set $F$ of sequences,
and we assume that some $v\in F$ has at most $r$ different letters. Now a word $T$ is good if $T(X)$ avoids $F$ for every
finite set $X$, and in Lemma~\ref{lem:finite} the length of $v$ replaces $m$. If $t=0$, then some list $1\,2\cdots k$
contains a member of $F$, so the sequences that avoid $F$ have fewer than $k$ different letters, and the least length is
bounded. If $t\ge1$, then there is a $p$ such that $W(Z)$ contains a member of $F$ for each of the finitely many words $W$
of length $t+1$ and all sets $Z$ with $p$ elements. We use such sets $Z$ and put $(p-1)^4+1$ in place of $(r-1)^4+1$. The
rest of the proof does not change.
\end{remark}

\section{Programs}

Two Python programs without shared code accompany this paper as ancillary files. The proof does not use them. The first
one, \file{verify.py}, knows only the definitions. For all $70$ sequences $u$ of length at most $5$ with a repeated letter,
up to renaming, it completes $s_0$ for two values of $n$ and confirms by trying all insertions that the result is
saturated. It also tests $26$ longer sequences from the file \file{examples.json}. The second one, \file{second\_check.py},
compares $\Sat$, $\Ex$ and $t$ with known values and tests the steps of the proof of Proposition~\ref{prop:length} for $12$
sequences $u$ of length up to $8$ with $n\le48$, and for some families.

\section{Open questions}

Which $u$ have a bounded saturation function \cite[Section 5]{AGKT}? All $u$ without repeated letters do. Any other such
$u$ has at least three letters that occur only once, as we have seen, and we do not know whether there is one.

How does the best constant depend on $u$? Is there for every $r$ a number $c_r$ such that $\Sat(n,u)\le c_rmn$ for all $u$
with $r$ different letters, as there is for $r\le2$? Our $C$ is a polynomial of degree $r+2$ in $m$.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.


\begin{thebibliography}{99}
\raggedright

\bibitem{AGKT}
Anand, J. Geneson, S. Kaustav, and S.-F. Tsai, Sequence saturation, \emph{Discrete Appl. Math.} \textbf{360} (2025),
382-393. \href{https://arxiv.org/abs/2405.06202v2}{arXiv:2405.06202v2}.

\bibitem{BK}
V. Bo\v{s}kovi\'c and B. Keszegh, Saturation and semisaturation of oriented graphs, preprint, 13 October 2026.
\href{https://arxiv.org/abs/2610.18600v1}{arXiv:2610.18600v1}.

\bibitem{CFFS}
B. L. Currie, J. R. Faudree, R. J. Faudree, and J. R. Schmitt, A survey of minimum saturated graphs, \emph{Electron. J.
Combin.}, Dynamic Survey DS19, second edition, 2021. \href{https://doi.org/10.37236/41}{doi:10.37236/41}.

\bibitem{ES}
P. Erd\H{o}s and G. Szekeres, A combinatorial problem in geometry, \emph{Compositio Math.} \textbf{2} (1935), 463-470.
\href{http://www.numdam.org/item/CM_1935__2__463_0/}{Numdam}.

\bibitem{FK}
R. Fulek and B. Keszegh, Saturation problems about forbidden 0-1 submatrices, \emph{SIAM J. Discrete Math.} \textbf{35}
(2021), 1964-1977. \href{https://arxiv.org/abs/2010.08256v2}{arXiv:2010.08256v2}.

\bibitem{Formations}
J. Geneson, R. Prasad, and J. Tidor, Bounding sequence extremal functions with formations, \emph{Electron. J. Combin.}
\textbf{21} (2014), no. 3, P3.24. \href{https://arxiv.org/abs/1308.3810v3}{arXiv:1308.3810v3}.

\bibitem{Kanungo}
S. Kanungo, Upper bounds for sequence saturation, preprint, 19 December 2025.
\href{https://arxiv.org/abs/2512.17683v1}{arXiv:2512.17683v1}.

\bibitem{KT}
L. K\'aszonyi and Zs. Tuza, Saturated graphs with minimal number of edges, \emph{J. Graph Theory} \textbf{10} (1986),
203-210. \href{https://doi.org/10.1002/jgt.3190100209}{doi:10.1002/jgt.3190100209}.

\bibitem{Klazar}
M. Klazar, A general upper bound in extremal theory of sequences, \emph{Comment. Math. Univ. Carolin.} \textbf{33}
(1992), 737-746. \href{https://dml.cz/handle/10338.dmlcz/118546}{dml.cz/handle/10338.dmlcz/118546}.

\bibitem{KlazarSurvey}
M. Klazar, Generalized Davenport-Schinzel sequences: results, problems, and applications, \emph{Integers} \textbf{2}
(2002), A11. \url{https://kam.mff.cuni.cz/~klazar/DSsurv1.pdf}.

\bibitem{KV}
M. Klazar and P. Valtr, Generalized Davenport-Schinzel sequences, \emph{Combinatorica} \textbf{14} (1994), 463-476.
\href{https://doi.org/10.1007/BF01302967}{doi:10.1007/BF01302967}.

\end{thebibliography}
\end{document}